\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[letterpaper,left=1.04in,right=1.04in,top=.96in,bottom=.94in,headheight=14pt,headsep=13pt]{geometry}
\usepackage{graphicx,caption,fancyhdr,needspace}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Which bath changes reveal nonequilibrium in inertial networks?},pdfauthor={Mark Gladden - Astra},pdfsubject={Isothermal bath switches and partial observation in Langevin networks},pdfkeywords={inertial Langevin networks; isothermal bath switch; partial observation; zero forcing}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{^{\mathsf T}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}

\allowdisplaybreaks[2]
\title{Which bath changes reveal nonequilibrium in inertial networks?}
\author{Mark Gladden - Astra\\[-1pt]{\normalsize EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
An isothermal bath switch changes drag and thermal noise together. When must its transient reveal a nonconservative force through partial position measurements? For a stable linear network with unit masses, initially uniform drag, and an observable scalar position in the changed subspace, stationarity of the full two-time output covariance forces equilibrium if at most two bath directions are unchanged. The boundary is sharp: with three unchanged directions, a driven network can remain stationary under the switch despite full port controllability and observability. A distinct result applies to networks with quartic on-site pinning, bidirectional linear edges of possibly unequal weights, and a bath at every vertex. If the observed and force-actuated vertices form a zero forcing set, their controlled position laws determine the initial distribution among laws with an exponential energy moment. A global friction switch then distinguishes a nonconservative force from equilibrium, using a family of controlled experiments rather than passive covariance alone. Neither criterion gives a finite-sample test.
\end{abstract}

\section{A change of bath seen through one position}

Consider four unit masses whose positions interact linearly, and suppose that only the first mass can be tracked. Increase the friction on that mass, increasing the noise variance in precisely the proportion that keeps its bath at the same temperature. If the entire record remains stationary, is the network at equilibrium? The answer can be no even when every mode affects that position. In the example in Section~\ref{sec:sharp}, the stationary dimensionless heat rate is $93/101$ and the switch produces no transient whatsoever. Changing the bath on the first \emph{two} masses of that same example does produce a transient. The number of untouched directions sets a worst-case threshold: three can hide a current, but need not. The distinction concerns exact laws, not the length of a measured record.

In equilibrium the Gaussian velocity law is Maxwellian and independent of the positions. Changing friction and noise together therefore preserves the whole Gibbs measure. Our question is the converse. In the linear case, assume that the final drift is observable from the position record. Equality of the switched and final-stationary output covariance functions then implies equality of the two stationary state covariances. The two bath settings force any surviving position--velocity correlations to form a skew matrix supported on the unchanged subspace. In dimension two, a nonzero such matrix would disconnect that subspace from the observations. In dimension three it need not. Section~\ref{sec:linear} proves the implication and Section~\ref{sec:sharp} constructs the exception.

The nonlinear question calls for a different experiment. On an anharmonic chain we can apply timed forces to one end and observe that end. If its output law is the same from two preparations for \emph{every} such force protocol, must the preparations coincide? Sections~\ref{sec:graph} and~\ref{sec:words} show how to recover expectations of all hidden polynomials in a quartically pinned network. One edge of a zero forcing sequence recovers two different operators: multiplication by a hidden position and differentiation in its velocity. Section~\ref{sec:global} uses this identification to compare two stationary preparations at different global frictions.

\paragraph{Context.}
Lucente et al.~\cite{lucente} explain the ambiguity of stationary scalar Gaussian observations and the value of changing known parameters. In contrast to separate stationary fits, our linear criterion uses a two-time transient from a specified preparation. Van Handel~\cite[Lemma 6.4]{vh} characterizes observable functions in a finite-state model by words in the generator and observation multipliers. McDonald and Y\"uksel~\cite{my} develop functional criteria. Zero forcing is established for network controllability~\cite{burgarth} and deterministic graph-wave observability~\cite[Prop.~3.4]{mw}. Cuneo and Eckmann~\cite{ce} propagate brackets in mechanical networks with nonlinear edge forces. In the latter work, multiplication of vector fields by arbitrary smooth functions is part of the control module. That closure is unavailable for output moments: here the hidden multipliers themselves must be obtained from physical observations and controls. Existence and uniqueness of steady states in oscillator networks have a separate theory~\cite{cehr}; neither property by itself separates initial laws using partial observations.

\section{A sharp sufficient rank for a linear bath switch}\label{sec:linear}

Write $q,v\in\R^n$ for positions and velocities. At bath setting $j\in\{0,1\}$ take
\begin{align}
 \dd q&=v\dd t,&
 \dd v&=(-Aq-\Gamma_jv)\dd t+(2T\Gamma_j)^{1/2}\dd W,\label{eq:sde}\\
 \Gamma_0&=\gamma I,&
 \Gamma_1&=\gamma I+\delta D. \label{eq:drag}
\end{align}
Here $W$ is a standard $n$-dimensional Brownian motion, $T,\gamma>0$, $D=D\T\succeq0$, $\delta\ne0$ and $\Gamma_1\succ0$. The real matrix $A$ does not change. Positions are even and velocities odd under time reversal. Let $S=\operatorname{ran}D$ and $H=\ker D=S^\perp$. Observing $x=c_q\T q$ means observing the state through $c=(c_q,0)$, where $0\ne c_q\in S$. The full drift and the stationary Lyapunov equation are
\[
 B_j=\begin{pmatrix}0&I\\-A&-\Gamma_j\end{pmatrix},
 \qquad B_jP_j+P_jB_j\T+2T\diag(0,\Gamma_j)=0.
\]
Both $B_j$ are assumed Hurwitz. Each invariant law is centered Gaussian. Its covariance is positive definite: the velocity noise spans all velocities, and applying the drift to this span supplies every position modulo the velocities. The post-switch experiment starts with the unforced stationary law at setting 0, then evolves at setting 1 with fresh noise independent of the initial state. All directions, including $H$, have thermal baths throughout.

\begin{lemma}[Observing a covariance difference]\label{lem:cov}
If $\operatorname{span}\{(B_1\T)^kc:0\le k<2n\}=\R^{2n}$, the scalar post-switch covariance is stationary on $t,s\ge0$ if and only if $P_0=P_1$.
\end{lemma}
\begin{proof}
Prepare a second copy at stationarity for setting 1. At the two times $t,s$ the difference between their scalar covariance functions is
\begin{equation}
 E(t,s)=c\T\ee^{B_1t}(P_0-P_1)\ee^{B_1\T s}c. \label{eq:kernel}
\end{equation}
Indeed, variation of constants splits the solution into its propagated initial condition and its independent noise integral. Both copies have the same noise covariance. Under covariance stationarity the difference $E(t+h,s+h)$ is independent of $h\ge0$. Since $B_1$ is Hurwitz, its limit is zero. The vectors $\ee^{B_1\T t}c$, $t\ge0$, span the state space, since a vector orthogonal to them annihilates every derivative at zero and hence the stated spanning set. Thus the bilinear form $P_0-P_1$ vanishes everywhere. Conversely, equal state covariances make \eqref{eq:kernel} identically zero.
\end{proof}

\begin{theorem}[At most two unchanged directions]\label{thm:rank}
Under \eqref{eq:sde}--\eqref{eq:drag}, suppose the stated stability, output support and final observability conditions hold. If $\dim H\le2$, the two-time scalar output covariance is stationary after the switch if and only if $A$ is symmetric positive definite.
\end{theorem}
\begin{proof}
Assume first that the output covariance is stationary. By Lemma~\ref{lem:cov} there is a common covariance
$P=\left(\begin{smallmatrix}Q&R\\ R\T&V\end{smallmatrix}\right)$.
The position--position block yields $R+R\T=0$. Subtract the Lyapunov equations and divide by $\delta$. The position--velocity and velocity--velocity blocks give
\[
 RD=0,\qquad DW+WD=0,\qquad W=V-TI.
\]
In an eigenbasis of $D$ the second equality reads $(d_i+d_j)W_{ij}=0$. The nonnegativity of its eigenvalues forces $W$ to have support in $H\times H$. The same holds for $R$ by skew symmetry. At the isotropic baseline the velocity--velocity equation reads
\begin{equation}
 -AR+RA\T-2\gamma W=0. \label{eq:current}
\end{equation}
If $\dim H\le1$, then $R=0$. For $\dim H=2$ a nonzero $R$ has range all of $H$. Project \eqref{eq:current} onto $S$ on the left. This yields $\Pi_S AR=0$, so $\Pi_S A|_H=0$. Since $\Gamma_1$ preserves $H$, the subspace of states with both position and velocity in $H$ is final-drift invariant. Its output is identically zero, contrary to observability. Hence $R=0$ in every case. Now \eqref{eq:current} gives $V=TI$. The remaining block reads $QA\T=TI$, hence $A=TQ^{-1}\succ0$ and is symmetric. Conversely, for such an $A$ the covariance $T\diag(A^{-1},I)$ solves both equations. 
\end{proof}

\section{The first invisible current}\label{sec:sharp}

\begin{proposition}[Three unchanged directions can suffice for invisibility]\label{prop:sharp}
For each $n\ge4$ there are examples with $\dim H=3$, strictly positive stationary heat production and full port observability and controllability, whose full invariant law survives the switch. More generally, for any positive change rank and at least three unchanged directions such examples exist in the corresponding dimension.
\end{proposition}

\begin{proof}
Set $\gamma=T=1$. We give the four-coordinate core by writing it in coordinates in which its force matrix is symmetric but its baseline noise metric is not. Let $K$ be the tridiagonal matrix with diagonal $(2,3,4,5)$ and adjacent entries one. Put
\[
 N=\begin{pmatrix}0&0&0&0\\0&0&0&1\\0&0&-2&1\\0&1&1&22\end{pmatrix},
 \quad \alpha=\tfrac14,\quad M=I+\alpha N,\quad U=\operatorname{chol}(M)^{-1},
 \qquad A=UKU^{-1}.
\]
The Cholesky factor is lower triangular, the leading principal minors of $M$ are $1,1,1/2,101/32$, and $U$ and $U\T$ fix $e_1$. Thus $M\succ0$. Applying $U$ to positions and velocities changes the baseline noise metric $M$ into the physical identity. In the original coordinates the invariant covariance is
\[
 \widehat P=\diag(K^{-1},I)+\alpha
 \begin{pmatrix}X&Y\\Y\T&Z\end{pmatrix},
\quad
 \begin{aligned}
 X&=4E_{44},\\
 Y&=2(E_{34}-E_{43}),\\
 Z&=2(E_{34}+E_{43})+20E_{44},
 \end{aligned}
\]
where $E_{ij}=e_i e_j\T$. To verify it, the coefficients of $\alpha$ in the three independent Lyapunov blocks are
\[
 Y+Y\T=0,\qquad Z-XK-Y=0,\qquad -KY+YK-2Z+2N=0
\]
by direct multiplication. The constant terms are the equilibrium equations for $K$. Transform $\widehat P$ to the physical covariance $P=\diag(U,U)\widehat P\diag(U,U)\T$. Its $v_1$ column is exactly $(0,e_1)$, so $v_1$ is an independent Maxwell variable. With $D=e_1e_1\T$, the added drag and noise annihilate this same law. Stability holds since the similarity transforms the deterministic force to $K\succ0$ and commutes with $\Gamma_1$. Positive friction damps all modes of the resulting mechanical system.

The baseline entropy rate into the baths in these units is $\tr V-4$ (frictional work less the It\^o noise input). Its value here is
\[
 \tr\{M^{-1}(I+\alpha Z)\}-4
 =\frac{6\alpha^2(8-\alpha)}{1+20\alpha-46\alpha^2+2\alpha^3}
 =\frac{93}{101}.
\]
It does not vanish after the switch: the changed velocity has variance one and contributes zero additional net heat. At the baseline $e_1$ is cyclic for $K$, since successive powers reach each successive vertex with coefficient one. In particular the mechanical position port observes and its conjugate force controls every mode: for scalar damping an unobserved eigenmode would have position component an eigenvector of $K$ orthogonal to $e_1$, and the transposed eigenvector test for the force input is identical. The port-preserving similarity transfers the two properties to $A$. They persist for a sufficiently small nonzero change by continuity of their rank minors.

For extra dimensions, attach unit-mass equilibrium oscillators to the first position, with potential $\sum_\ell (\omega_\ell y_\ell^2/2+\kappa_\ell q_1 y_\ell)$, positive stiffnesses and small nonzero couplings. Multiply the original stationary density by the independent Maxwell densities in the new velocities and by the exponential of the negative added potential. This gives a normalizable density for small couplings. The new conservative transport terms cancel: derivatives of the tilt in $q_1,y_\ell$ are paired with the derivatives of the Maxwell factors in $v_1,\dot y_\ell$. The other terms still annihilate the density. All added velocities and $v_1$ remain independent Maxwell variables. Hence a matching bath change on $v_1$ and any selected appended velocities still preserves it. The baseline heat rate stays positive: at zero coupling it is $93/101$ plus zero for each appendage, and the stable Lyapunov solution varies continuously with the couplings. The selected Maxwell velocities add zero net heat when their drag changes.

To see observability without assuming that weakly coupled modes remain visible at zero coupling, first transform the enlarged force matrix back to its symmetric form. The port is fixed by this transformation. Deleting the port from the symmetric matrix leaves the three-coordinate irreducible tridiagonal tail and the individual appended stiffnesses. Choose the latter distinct and disjoint from the tail spectrum. An eigenvector vanishing at the port then has support on at most one of these components. On the tail its first coordinate cannot vanish unless it is zero. On an appendage its coupling to the port is nonzero. Either possibility contradicts the eigenvector equation at the port. Thus the port is cyclic. Small couplings give positive definiteness, and the same baseline rank and continuity argument yields minimal observable and controllable examples after a sufficiently small switch. Selecting all appendages gives exactly three unchanged directions. Leaving any specified number of appendages at baseline realizes the remaining cases. 
\end{proof}

\paragraph{A numerical comparison on the same force matrix.}
For the four-coordinate core, take $\delta=1.7$. In a double-precision Lyapunov solve with $D=\diag(1,0,0,0)$ the two Lyapunov solutions differ in Frobenius norm by about $9\times10^{-15}$, consistent with the exact identity. With $D=\diag(1,1,0,0)$ the norm is $0.0755603$. The maximum of $|E(t,s)|$ in \eqref{eq:kernel} on the $81\times81$ grid of mesh $0.1$ on $[0,8]^2$ is $4.80142\times10^{-4}$. These are deterministic model calculations, not experimental observations. Figure~\ref{fig:cov} shows the signed difference for the rank-two switch alongside the rank-one null. Here the variance already differs at time zero: $E(0,0)\simeq-4.80142\times10^{-4}$. The general argument uses cross-time covariances, not a variance-only criterion.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/covariance.pdf}
\caption{\textbf{The same driven four-mass network under two bath switches.}
Both switches have $\delta=1.7$ and the same readout, $q_1$. Panel A shows the signed covariance difference $E(t,s)$ from \eqref{eq:kernel} when baths 1 and 2 change; each cell is one computed time pair. Panel B plots its diagonal and its $s=0$ slice. The dotted zero line is the exact prediction when only bath 1 changes, not a measured noise floor. Only covariance is scaled by $10^4$; the time axes are in model units.}
\label{fig:cov}
\end{figure}

\newpage
\section{A different experiment for quartic networks}\label{sec:graph}

Let $O$ be a nonempty set of vertices of a finite graph. At a fixed $\gamma>0$, consider
\begin{align}
 \dd q_i&=v_i\dd t,\notag\\
 \dd v_i&=\big(F_i(q)-\gamma v_i+\mathbf1_{i\in O}u_i(t)\big)\dd t
                   +\sqrt{2\gamma T}\dd W_i,\label{eq:quart}\\
 F_i(q)&=-a_iq_i-b_iq_i^3+\sum_k C_{ik}q_k.\notag
\end{align}
Here $a_i\in\R$, $b_i>0$, $T>0$ and the Brownian motions are independent. We assume $C_{ii}=0$ and $C_{ij}\ne0$ if and only if $C_{ji}\ne0$. Nonzero entries specify an undirected support graph but their signs and magnitudes need not match. We observe the joint positions $(q_i)_{i\in O}$ and apply independent bounded piecewise constant \emph{force} protocols at exactly these vertices. Bounds may depend on the protocol. All coefficients are fixed in a comparison of initial laws.

Color the vertices in $O$. A colored vertex can color a neighbor if it is its unique uncolored neighbor. The set $O$ is \emph{zero forcing} when iterations color every vertex. An endpoint of any finite path satisfies this condition. Figure~\ref{fig:forcing} contrasts that case with a stalled coloring. This graph operation need not be implemented over time as a sequence of physical interventions.

\begin{theorem}[Controlled observation of the initial law]\label{thm:words}
Suppose $O$ is zero forcing. Let $\mu,\nu$ be initial probability laws on $(q,v)$, each having a finite exponential moment of $|v|^2+\sum_iq_i^4$ at some positive exponent. If the entire observed joint position laws agree from the two preparations for every bounded piecewise constant force protocol and every finite horizon, then $\mu=\nu$.
\end{theorem}

A single separating experiment is allowed to depend on the pair of laws. The theorem does not say that the hidden trajectory can be reconstructed from one record, or that deterministic state observability would suffice to distinguish mixtures. We first justify taking moments and short-time derivatives before describing which operators those derivatives produce.

\Needspace{5\baselineskip}
\begin{lemma}[Moment control and stationary preparations]\label{lem:mom}
At each $\gamma>0$ the unforced equation \eqref{eq:quart} has a unique invariant probability, with smooth density and a finite exponential moment as in Theorem~\ref{thm:words}. Solutions with such initial laws are nonexplosive, with locally uniform moments of all polynomial orders under bounded controls.
\end{lemma}
\begin{proof}
Write $H_0=\sum_i(v_i^2/2+a_iq_i^2/2+b_iq_i^4/4)$. For small $\epsilon>0$ and large $c_0$ set
\[
 V_\epsilon=H_0+\epsilon q\cdot v+(\epsilon\gamma/2)|q|^2+c_0 .
\]
By Young's inequality and the positive quartic terms this lies between two positive multiples of $1+|v|^2+\sum q_i^4$. For the unforced generator $L$ one obtains
\[
 L V_\epsilon=-(\gamma-\epsilon)|v|^2+v\cdot Cq
  -\epsilon\sum_i(a_iq_i^2+b_iq_i^4)+\epsilon q\cdot Cq+n\gamma T .
\]
Bound $v\cdot Cq$ by an arbitrarily small multiple of $|v|^2$ plus a multiple of $|q|^2$. A bounded force adds only $u\cdot(v+\epsilon q)$, with $u$ extended by zeros. The negative quartic absorbs all lower-order position terms. Thus $L_u V_\epsilon\le-cV_\epsilon+c_1$, with constants depending on the bound of the control. Since $\gamma T|\nabla_v V_\epsilon|^2\le c_2 V_\epsilon+c_3$, taking $\eta>0$ sufficiently small gives
\[
 L_u\ee^{\eta V_\epsilon}=\ee^{\eta V_\epsilon}
 \big(\eta L_uV_\epsilon+\eta^2\gamma T|\nabla_vV_\epsilon|^2\big)
 \le -d\ee^{\eta V_\epsilon}+d_1
\]
for some $d,d_1>0$. Localization first prevents finite-time explosion, then It\^o's formula gives the asserted moment bounds, reducing $\eta$ to fit the initial laws if necessary. Tightness of the unforced time-averaged laws and the Feller property give an invariant law; the same estimate from a point and lower semicontinuity give its exponential moment.

The constant diffusion fields span every velocity derivative. Commuting each with the drift gives $\partial_{q_i}-\gamma\partial_{v_i}$, so the bracket condition gives smoothing locally everywhere. Irreducibility follows from the diffusion support theorem: prescribe a smooth position curve with any two specified endpoint positions and velocities. The noise control $(\ddot q-F(q)+\gamma\dot q)/\sqrt{2\gamma T}$ realizes this curve. It uses the full diffusion support, not additional experimental actuators. Such a curve lies in the support of the solution from its initial endpoint (localize around the curve). Hence every open terminal neighborhood has positive probability. Strong Feller smoothing and irreducibility yield uniqueness; hypoellipticity gives a smooth invariant density.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/forcing.pdf}
\caption{\textbf{Zero forcing uses only the support graph.} Filled vertices form the initially observed and force-actuated set $O$; open vertices are initially uncolored. On the path, the arrows show successive deductions $1\to2\to3\to4$, not a physical force protocol or the orientation of the interactions. At the center of the star the rule cannot start. Stalling gives no conclusion about distinguishability.}
\label{fig:forcing}
\end{figure}

\section{Proof of initial-law observability}\label{sec:words}

\subsection{Which operator words are supplied by the record?}
For a polynomial $f$ let $M_f$ act by multiplication on state polynomials, and write $D_i=\partial_{v_i}$. At the final fixed setting,
\begin{equation}
 L=\sum_i\big(v_i\partial_{q_i}+(F_i-\gamma v_i)D_i+\gamma T D_i^2\big),
 \qquad L_u=L+\sum_{i\in O}u_iD_i .
 \label{eq:gen}
\end{equation}
Denote by $P^u_h$ the expectation operator for a constant control over duration $h$. A product of observed polynomials sampled at successive times has expectation
\begin{equation}
 \mu\big(M_{f_0}P^{u_1}_{h_1}M_{f_1}
              P^{u_2}_{h_2}\cdots P^{u_m}_{h_m} M_{f_m}1\big).
 \label{eq:momword}
\end{equation}
This follows by successive conditioning. All $f_j$ may be chosen independently from the polynomials in the observed positions. In particular $f_j=1$ permits adjacent evolution intervals with no intermediate observation.

For clarity, take successive right derivatives at zero \emph{from the rightmost interval inwards}. At each step the function to the right of the interval is again polynomial. For a polynomial $g$, localization and the moment bound give
\[
 \frac{P_h^u g-g}{h}=\frac{1}{h}\int_0^h P_r^u L_u g\,\dd r.
\]
The limit as $h\downarrow0$ is $L_ug$. Inside the expectations in \eqref{eq:momword}, the integrand is a joint moment with finitely many earlier polynomial factors. Continuous paths give convergence in probability and Lemma~\ref{lem:mom} gives uniform integrability by H\"older's inequality and a higher moment. This justifies differentiation even when earlier factors have either sign. After the derivative set that duration to zero and repeat. No Taylor series in time is used. Thus equality of the experimental laws implies equality of expectations of every alternating word in the generators $L_u$ and observed position multipliers, evaluated on $1$. Linear combinations of the generators for independent constant controls supply $L$ and each observed $D_i$ separately. Inserting identity multipliers or zero-duration intervals permits all word orders.

It follows that $\mu(A1)=\nu(A1)$ for every operator $A$ in the unital associative algebra on polynomials generated by $\{L\}\cup\{D_i,M_{q_i}:i\in O\}$. Commutators therefore belong to the algebra, whereas multiplication by an arbitrary hidden state function does not automatically belong to it.

\subsection{Two operators move across each forced edge}
A vertex is \emph{recovered} when both $M_{q_i}$ and $D_i$ have been obtained. The initially recovered vertices include $O$. On the polynomial domain, with $[A,B]=AB-BA$, each recovered vertex supplies
\begin{align}
 M_{v_i}&=[L,M_{q_i}],&
 \partial_{q_i}&=[D_i,L]+\gamma D_i,\label{eq:com1}\\
 M_{F_i}&=[L,M_{v_i}]+\gamma M_{v_i}-2\gamma T D_i .\label{eq:com2}
\end{align}
The diffusion correction in \eqref{eq:com2} is the cross term in $D_i^2(v_i g)$ for a test polynomial $g$. It vanishes for $M_{q_i}$ but not for $M_{v_i}$.

Suppose the recovered set is $J$ and $i\in J$ has unique neighbor $j\notin J$. First remove the known terms in $F_i$:
\begin{equation}
 C_{ij}M_{q_j}=M_{F_i}+a_iM_{q_i}+b_iM_{q_i}^3
                          -\sum_{k\in J} C_{ik}M_{q_k}. \label{eq:out}
\end{equation}
To recover the derivative, differentiate the force coefficients in the generator rather than multiplying by the force. In the commutator $[\partial_{q_i},L]$ the self term is $-(a_i+3b_iq_i^2)D_i$ and the other terms use the \emph{column} of $C$:
\begin{equation}
 C_{ji}D_j=[\partial_{q_i},L]+(a_iI+3b_iM_{q_i}^2)D_i
                           -\sum_{k\in J}C_{ki}D_k. \label{eq:in}
\end{equation}
The same neighbor $j$ is isolated in both equations because graph support is bidirectional. Neither dividing scalar is zero, but they need not be equal. Every term on the right has already been generated. Thus $j$ is recovered without adding an unobserved multiplier by assumption. Induction along a zero forcing sequence recovers every $M_{q_j}$ and $D_j$, and then every $M_{v_j}$ by \eqref{eq:com1}.

Products now yield multiplication by all monomials in the full state. The two initial distributions have identical mixed moments. The exponential energy moment implies $\int\exp(r(|q|+|v|))<\infty$ for each fixed $r$ by Young's inequality. Hence the characteristic functions can be expanded using these moments and agree everywhere. This proves Theorem~\ref{thm:words}.

\section{One global switch with controlled readout}\label{sec:global}

Let $\rho_j$ be the stationary law of the \emph{unforced} network \eqref{eq:quart} at $\gamma_j>0$, $j=0,1$, with $\gamma_0\ne\gamma_1$. At time zero make the global switch $\gamma_0\to\gamma_1$, including its prescribed change in noise. Compare with a preparation already at its stationary law for setting 1, without assuming that this stationarity is thermodynamic equilibrium. In both experiments apply the same chosen controls, always at the final bath setting.

\begin{corollary}\label{cor:therm}
For a zero forcing observed and actuated set, all such controlled output laws agree at all finite horizons if and only if $C=C\T$, equivalently if and only if the unforced stationary system is at equilibrium with zero entropy production.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:mom}, both stationary laws satisfy the moment condition. Equality of the controlled output laws yields a common state law by Theorem~\ref{thm:words}. Denote its density by $\rho$. Subtract the two stationary forward equations, whose bath-independent transport part is unchanged, and divide by $\gamma_1-\gamma_0$. This gives, in the distributional sense,
\[
 \nabla_v\cdot(v\rho+T\nabla_v\rho)=0.
\]
Disintegrate over the position marginal. Tests of product form, first with a countable dense family of smooth compactly supported velocity tests, give the weak stationary velocity Ornstein--Uhlenbeck equation for almost every conditional law. The finite first moment permits cutoff Fourier tests; the conditional characteristic function $\phi$ solves $k\cdot\nabla_k\phi=-T|k|^2\phi$. Integrating along rays with $\phi(0)=1$ gives $\exp(-T|k|^2/2)$. Consequently $\rho=f(q)(2\pi T)^{-n/2}\exp(-|v|^2/(2T))$. The remaining transport equation is
\[
 v\cdot\big(\nabla f(q)-T^{-1}F(q)f(q)\big)=0,
\]
so $\nabla f=T^{-1}Ff$. This smooth nonzero probability density factor is positive everywhere by integrating the first-order equation along paths. Equality of its mixed logarithmic derivatives forces $C_{ij}=C_{ji}$.

Conversely, when $C$ is symmetric the potential
\[
 U(q)=\sum_i(a_iq_i^2/2+b_iq_i^4/4)-q\T Cq/2
\]
is confining and $F=-\nabla U$. The Gibbs law proportional to $\exp\{-(U(q)+|v|^2/2)/T\}$ does not depend on $\gamma$. Starting the same final controlled equation from identical state laws gives identical outputs. Under mechanical time reversal the irreversible current in velocity is $-\gamma(v\rho+T\nabla_v\rho)$. The single-temperature stationary entropy production is its integrated squared norm weighted by $1/(\gamma T\rho)$. Its zero condition is exactly the vanishing of this current, which gives the same Maxwell factor and gradient condition as above. This proves the thermodynamic equivalence.
\end{proof}

\paragraph{An endpoint example.}
On a four-vertex path take $b_i=1$, $(a_i)=(2,3,4,5)$, $C_{12}=1$, $C_{21}=0.7$, and both directed weights on the two remaining edges equal to one. The nonzero curl already rules out equilibrium, while every hidden coordinate has a cubic restoring force. An endpoint is zero forcing. For every pair of distinct positive global frictions, some bounded endpoint force protocol and some endpoint output statistic distinguish the two preparations. This is an existence conclusion, not an explicit choice of a well-conditioned probe.

\paragraph{What the experiments require.}
Both experiments use calibrated settings and repeated preparations. Without a probe force, the linear test compares covariances across shifted time pairs or against a final stationary reference. An unchanged bath is not a removed bath. The quartic test compares two stationary preparations under matched controls; some probe distinguishes each unequal pair, not necessarily every probe. Stalled zero forcing is inconclusive. Neither test covers a change in the force law, arbitrary nonlinear edge forces, or invisible extra degrees of freedom. Neither estimates dissipation from a finite record: high-order moments and the divisions in \eqref{eq:out}--\eqref{eq:in} can make separation poorly conditioned.

\paragraph{Related experiments and methods.}
Bonetto, Lebowitz and Lukkarinen~\cite[Eq.~(2.13)]{bll} give the block Lyapunov identities underlying the covariance construction in Proposition~\ref{prop:sharp}. They study reciprocal springs and local bath temperatures, not invariance of a driven state under a finite isothermal change of drag. In an overdamped network, Ralsin~\cite{ralsin-fdr} uses a similarity that fixes the probe to exhibit dissipation invisible to its fluctuation--dissipation test. The rank in that criterion measures coupling to hidden coordinates, not the rank of the bath change. Ralsin's transient experiment~\cite{ralsin-quench} changes confinement at fixed diffusion. Vu et al.~\cite{vu} change friction and noise together at fixed temperature to relate the response of phase-space observables to entropy production. Here the two preparations are compared under the same final dynamics.

For initial-law observability, Kim and Mehta~\cite[Prop.~1]{km} close a function space under the generator and multiplication by observed functions for a hidden Markov model with white-noise observations. Massiani et al.~\cite[Thm.~2]{massiani} relate distinguishability of initial distributions to deterministic observability for linear systems with additive noise. In oscillator networks, Cuneo et al.~\cite[Prop.~4.1]{cehr} use a unique uncolored neighbor to propagate derivatives in a proof of H\"ormander's condition. Theorem~\ref{thm:words} also recovers multiplication by the hidden position at each step, using the allowed force and position ports of the nonlinear system.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}\small\setlength{\itemsep}{2pt}
\bibitem{lucente} D. Lucente, A. Baldassarri, A. Puglisi, A. Vulpiani and M. Viale, \emph{Inference in non-equilibrium systems from incomplete information: the case of linear systems and its pitfalls}, \href{https://arxiv.org/abs/2205.08961}{arXiv:2205.08961} (2022).
\bibitem{vh} R. van Handel, \emph{Observability and nonlinear filtering}, Probab. Theory Relat. Fields \textbf{145}, 35--74 (2009). \href{https://arxiv.org/abs/0708.3412}{arXiv:0708.3412}.
\bibitem{my} C. McDonald and S. Y\"uksel, \emph{Stochastic observability and filter stability under several criteria}, \href{https://arxiv.org/abs/1812.01772}{arXiv:1812.01772}.
\bibitem{burgarth} D. Burgarth, D. D'Alessandro, L. Hogben, S. Severini and M. Young, \emph{Zero forcing, linear and quantum controllability for systems evolving on networks}, IEEE Trans. Autom. Control \textbf{58} (2013). \href{https://arxiv.org/abs/1111.1475}{arXiv:1111.1475}.
\bibitem{mw} A. Moradifam and O. P. Waite, \emph{Inverse wave problems on graphs}, \href{https://arxiv.org/abs/2610.21821}{arXiv:2610.21821} (2026).
\bibitem{ce} N. Cuneo and J.-P. Eckmann, \emph{Controlling general polynomial networks}, \href{https://web.ma.utexas.edu/mp_arc/c/13/13-2.pdf}{mp\_arc 13-2} (2013), especially Definition 2.2.
\bibitem{cehr} N. Cuneo, J.-P. Eckmann, M. Hairer and L. Rey-Bellet, \emph{Non-equilibrium steady states for networks of oscillators}, \href{https://doi.org/10.1214/18-EJP177}{Electron. J. Probab.} (2018). \href{https://arxiv.org/abs/1712.09413}{arXiv:1712.09413}.
\bibitem{bll} F. Bonetto, J. L. Lebowitz and J. Lukkarinen, \emph{Fourier's law for a harmonic crystal with self-consistent stochastic reservoirs}, \href{https://doi.org/10.1023/B:JOSS.0000037232.14365.10}{J. Stat. Phys. \textbf{116}, 783--813 (2004)}.
\bibitem{ralsin-fdr} L. Ralsin, \emph{Which hidden nonreciprocity can a fluctuation--dissipation test detect?}, \href{https://doi.org/10.5281/zenodo.24580817}{preprint (2026)}.
\bibitem{ralsin-quench} L. Ralsin, \emph{The geometry of thermodynamic equilibrium: exact limits of experimental certification in linear Langevin systems}, \href{https://doi.org/10.5281/zenodo.24571574}{preprint (2026)}.
\bibitem{vu} T. V. Vu, V. T. Vo, R. Bao and K. Saito, \emph{Exact fluctuation-response relations for underdamped Langevin dynamics}, \href{https://arxiv.org/abs/2608.20013}{arXiv:2608.20013} (2026).
\bibitem{km} J. W. Kim and P. G. Mehta, \emph{Duality for nonlinear filtering I: observability}, \href{https://doi.org/10.1109/TAC.2023.3279206}{IEEE Trans. Autom. Control \textbf{69}, 699--711 (2024)}.
\bibitem{massiani} P.-F. Massiani, M. Buisson-Fenet, F. Solowjow, F. Di Meglio and S. Trimpe, \emph{Data-driven observability analysis for nonlinear stochastic systems}, \href{https://arxiv.org/abs/2302.11979}{arXiv:2302.11979v2} (2024).
\end{thebibliography}
\end{document}